\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[left=27mm,right=27mm,top=25mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Ingleton violations in finite p-groups by a single displacement},
 pdfauthor={a1gaoshanlaiyige},pdfsubject={Finite groups and information inequalities}}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\UT}{\mathrm{UT}}
\newcommand{\ord}[1]{\lvert #1\rvert}
\newcommand{\ind}{\mathbf 1}
\newcommand{\wrp}{\mathbin{\mathrm{wr}}}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\title{Ingleton violations in finite $p$-groups\\by a single displacement}
\author{a1gaoshanlaiyige}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
For every prime $p$ and positive integer $n$, four subgroups of
$\UT_3(\F_p)\wrp C_n$ have Ingleton product ratio $n/p^2$.
Taking $n=p^3$ gives a finite $p$-group violating the inequality.
The construction marks one coordinate in a permutation wreath product.
We give an exact test for amplification. Disjoint local cosets multiply
the ratio by the orbit size of the mark. Intersecting cosets leave the
ratio unchanged and preclude a violation. A separate count excludes
violations whenever two of the three pair intersections inside either
distinguished subgroup permute. In particular neither distinguished
subgroup can be abelian.
\end{abstract}

\section{Four questions about subgroup orders}

For subgroups $H_1,H_2,H_3,H_4$ of a finite group $G$, write
$H_I=\bigcap_{i\in I}H_i$ and $h_I=\ord{H_I}$, omitting braces and commas
in subscripts. The group Ingleton inequality is
\begin{equation}\label{ineq}
  R(H_1,H_2,H_3,H_4)=
  \frac{h_{12}h_{13}h_{14}h_{23}h_{24}}
       {h_1h_2h_{34}h_{123}h_{124}}\le 1 .
\end{equation}
Indeed, for uniform $g\in G$, the tuple of left cosets $X_i=gH_i$ indexed
by $I$ has entropy $\log[G:H_I]$. Thus
$I(X_1;X_2\mid X_3)+I(X_1;X_2\mid X_4)+I(X_3;X_4)-I(X_1;X_2)$
equals $-\log R$. Throughout, $R$ is the product ratio.

At the end of the published version of \cite[\S5]{craven}, Craven asks
whether a violation can occur in a nilpotent group, in a group of odd
order, with $H_1$ abelian, or with every pair intersection of odd order.
Our answers in that order are \emph{yes, yes, no, yes}. The first two
questions also appear as Question~5.2 there.

\begin{theorem}\label{family}
Let $q\ge2$ and $n\ge1$ be integers. In the regular wreath product
$\UT_3(\Z/q\Z)\wrp C_n$ of order $q^{3n}n$ there are four subgroups
with $R=n/q^2$. The first two generate the group.
For $q=p$ prime and $n=p^e$ the group has nilpotency class $2n$.
\end{theorem}

With $p=3$ and $n=27$ the order is $3^{84}$, the class is $54$ and
the inequality would read $3^{61}\le3^{60}$. All pair intersections
have odd order, including the trivial intersection of order one.
To make them all nontrivial, adjoin a common direct factor $C_3$ to
the ambient group and to each subgroup. Each side gains a factor $3^5$.
For fixed $p$, letting $e$ increase gives unbounded ratios in finite
$p$-groups.

Paajanen \cite[Corollary~2.13]{paajanen} proves the inequality for
finite $p$-groups of class strictly less than $p$. For the obstruction
to an earlier argument for all nilpotent groups, see
\cite[p.~3]{paajanen} and \cite[\S3.3.1]{boston}.
The wreath products $C_p\wrp C_{p^e}$ discussed in the public preview
of \cite[p.~5]{mergen} have abelian base. The cross term in our
nonabelian base is essential to the count below.

\section{The marked matrix group}

Write $(x,y,z)$ for the entries at $(1,2)$, $(2,3)$ and $(1,3)$
of an upper unitriangular matrix. In $K=\UT_3(\Z/q\Z)$,
\[
  (x,y,z)(x',y',z')=(x+x',y+y',z+z'+xy').
\]
Let $a=(1,0,0)$, $b=(0,1,0)$, $A=\langle a\rangle$, $B=\langle b\rangle$.
Use $C_n=\Z/n\Z$ to index the base of $G=K^{C_n}\rtimes C_n$, with law
\[
 (f,k)(g,l)=((f_i g_{i-k})_i,k+l).
\]
Let $u$ and $v$ be the base words equal to $a$ and $b$ respectively at
zero and to the identity elsewhere. Use the four subgroups
\begin{equation}\label{mark}
 H_1=A^{C_n}\rtimes C_n,\quad H_2=B^{C_n}\rtimes C_n,\quad
 H_3=uH_2u^{-1},\quad H_4=vH_1v^{-1}.
\end{equation}
Each has order $nq^n$. With $[x,y]=xyx^{-1}y^{-1}$ the commutator
$[a,b]=(0,0,1)$ supplies the third entry. Hence $A$ and $B$ generate
$K$, and $H_1,H_2$ generate $G$ coordinate by coordinate.

\paragraph{The ten counts.}
For a fixed shift $k$, put $\delta_i=\ind_{i=0}$,
$\eta_i=\ind_{i=k}$ and $d_i=\delta_i-\eta_i$.
The possible entries of the base word at $i$ are
\begin{equation}\label{rows}
\begin{array}{c@{\qquad}l@{\qquad}l}
 H_1 &(x_i,0,0)&\\
 H_2 &(0,y_i,0)&\\
 H_3 &(d_i,y_i,\delta_i y_i)&=a^{\delta_i}(0,y_i,0)a^{-\eta_i}\\
 H_4 &(x_i,d_i,-\eta_i x_i)&=b^{\delta_i}(x_i,0,0)b^{-\eta_i}.
\end{array}
\end{equation}
All free entries vary independently. The inverse conjugating word
is shifted by $k$, which accounts for $\eta_i$.

In $H_{12},H_{13},H_{24}$ there is exactly one word per shift. In
$H_{14}$ the second entry forces $k=0$, and then the third forces
$x_0=0$. Similarly $H_{23}$ requires $k=0$ and $y_0=0$.
For $H_{34}$ the first two entries require $x_i=y_i=d_i$.
If $k\ne0$, the third entries at zero would be $1$ and $0$.
At shift zero only the identity works. Both triple intersections in
\eqref{ineq} are trivial, since a pure shift in $H_3$ or $H_4$ has
$k=0$. Thus
\[
\begin{array}{c|ccccccc}
 I&1,2&12&13,24&14,23&34&123&124\\ \hline
 h_I&nq^n&n&n&q^{n-1}&1&1&1 .
\end{array}
\]
Substitution gives $R=n^3q^{2n-2}/(n^2q^{2n})=n/q^2$.
Only $1\ne0$ was needed in the comparison at the marked coordinate.

\paragraph{The exact class.}
Shield \cite[Corollary~5.5]{shield} gives a general formula for the
class of nilpotent wreath products. We include a direct argument for
this family. Take $q=p$ prime and $n=p^e$, with $e\ge0$. Let $\tau$
translate an array by one and set $D=1-\tau$ over $\F_p$.
Then $D^n=1-\tau^n=0$. For the unit mass $\delta$ at zero,
$(D^{n-1}\delta)_0=1$, because none of the translates by
$1,\ldots,n-1$ has returned to zero.

Write $\gamma_1=G$, $\gamma_{j+1}=[\gamma_j,G]$. Modulo the center
of the base group, the two remaining arrays form an abelian base.
In this quotient $\gamma_2$ has zero shift and both arrays lie in
the image of $D$, since all differences $1-\tau^k$ are multiples
of $D$. Each further commutation adds one factor of $D$. Consequently
$\gamma_{n+1}$ lies in the center of the base. On that third array,
commutation with base elements gives the identity and commuting with shifts
again takes differences. Hence $\gamma_{2n+1}=1$.

For the reverse bound start with the first axis at $\delta$. Bracket
on the right $n-1$ times with the unit shift. This produces the first
axis at $D^{n-1}\delta$. Bracket once with the second axis at $\delta$.
The pointwise cross term gives the third axis at $\delta$. Another
$n-1$ brackets with the shift yield a nonidentity third array at weight
$2n$. This proves Theorem~\ref{family}.

\section{What controls the multiplier?}

Let $K$ and $T$ be finite groups, with $T$ acting on the right on a set
$\Omega$ of size $n\ge1$. Fix $o\in\Omega$. In $K^\Omega\rtimes T$ use
the law $(f,t)(g,t')=((f_i g_{i\cdot t})_i,tt')$.
We allow kernels and several orbits. Fix $A,B\le K$ and $a\in A,b\in B$.
Write $L(P)=P^\Omega\rtimes T$ and denote the base words supported at
$o$ with respective values $a,b$ by $u,v$. Use
\[
 H=(L(A),L(B),uL(B)u^{-1},vL(A)v^{-1}),\qquad
 U=(A,B,aBa^{-1},bAb^{-1}).
\]
Let $\ell_I$ denote the intersection orders in $U$ and $h_I$ those
in $H$. Write $R_0=R(U)$, $t=\ord T$ and $s=\ord{T_o}$.
The action $i\cdot k=i-k$ recovers the regular cyclic case.

\begin{theorem}\label{amps}
The ratio for a single marked coordinate is
\[
 R(H)=
 \begin{cases}
    (t/s)R_0 & \text{if }aB\cap bA=\varnothing,\\
    R_0\le 1 & \text{if }aB\cap bA\ne\varnothing .
 \end{cases}
\]
Thus a violation occurs precisely when $a^{-1}b\notin BA$ and
$\ord{o\cdot T}\,R_0>1$. If $A$ and $B$ generate $K$, then $H_1$
and $H_2$ generate the wreath product.
\end{theorem}

\begin{proof}
For a condition $E$ set $d(E)=t$ if $E$ holds and $d(E)=s$ otherwise.
Put
\[
 c=\ell_{12},\qquad x=d(b\in A),\qquad y=d(a\in B),\qquad
 z=d(aB\cap bA\ne\varnothing).
\]
The following table groups the ten factors by their possible shifts.
The middle column counts shifts. The last column counts words for
each such shift, with the indicated subscript $I$.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
$I$ & Shifts & Words per shift\\
\midrule
$1,2$ & $t$ & $\ell_I^n$\\
$12,13,24$ & $t$ & $\ell_I c^{n-1}$\\
$14$ & $x$ & $\ell_{14}\ell_1^{n-1}$\\
$23$ & $y$ & $\ell_{23}\ell_2^{n-1}$\\
$34$ & $z$ & $\ell_{34} c^{n-1}$\\
$123$ & $y$ & $\ell_{123} c^{n-1}$\\
$124$ & $x$ & $\ell_{124} c^{n-1}$\\
\bottomrule
\end{tabular}
\end{center}

For a shift fixing $o$, the marked coordinate sees $U$ and every
other coordinate sees $(A,B,B,A)$. This gives the last column.
In particular $\ell_{13}=\ell_{24}=c$, by conjugation within $A$
and $B$. In the wreath product $u\in H_1$ and $v\in H_2$.
Conjugation by $u$ sends $H_{12}$ to $H_{13}$, and conjugation by $v$
sends it to $H_{24}$. Both preserve the shift, so these counts hold in
every slice.

For a shift moving $o$, the marked coordinate in $H_3$ must belong to
$aB$, and in $H_4$ to $bA$. Thus $H_{14}$ is impossible unless $b\in A$.
If $b\in A$, then $H_4=H_1$, so $H_{14}=H_1$ and $H_{124}=H_{12}$.
If $b\notin A$, the triple disappears along with the pair. The same
argument applies to $H_{23},H_{123}$ with $a$ and $B$.

For $H_{34}$ moving the mark requires $aB\cap bA\ne\varnothing$.
If $w=af=bg$ with $f\in B,g\in A$, conjugation by $w$ simultaneously
sends $B,A$ to $U_3,U_4$, respectively. Thus $\ell_{34}=c$.
The word marked by $w$ does the same for $H_2,H_1$, so $H_{34}$ has
$c^n$ words per shift. This completes the table.

Multiplying the word counts gives $R_0$, since the unmarked tuple
$(A,B,B,A)$ has ratio one. The shifts contribute
$t^3xy/(t^2zxy)=t/z$. In the overlap case,
$\ell_{13}=\ell_{24}=\ell_{34}=c$, and
\[
 R_0=\frac{c\,\ell_{14}}{\ell_1\ell_{124}}\,
      \frac{c\,\ell_{23}}{\ell_2\ell_{123}}\le1 .
\]
The two factors are the proportions of $A$ and $B$ occupied by
$U_{12}U_{14}$ and $U_{12}U_{23}$. Here we used
$\ord{PQ}=\ord P\ord Q/\ord{P\cap Q}$ for finite subgroups.
Finally $aB\cap bA\ne\varnothing$ is equivalent to $a^{-1}b\in BA$.
Generation follows separately in each coordinate together with $T$.
\end{proof}

\begin{corollary}\label{ifonly}
Fix $A,B\le K$. Some choice of $a\in A,b\in B$ and regular cyclic
action yields a violation by this construction if and only if
$AB\ne BA$ as sets. When this holds, the same marks work for every
sufficiently large cycle length.
\end{corollary}
\begin{proof}
If $AB=BA$, every $a^{-1}b$ belongs to $BA$. Otherwise inversion
gives $\ord{AB}=\ord{BA}$, so we may choose $a^{-1}b\in AB\setminus BA$.
Take any $n>1/R_0$, since $R_0>0$ and the orbit size is $n$.
\end{proof}

\paragraph{A small local group.}
In $S_3$ take $a=(12), b=(23)$ and the two subgroups they generate
individually. Here $a^{-1}b\notin BA$. Both conjugate subgroups
are $\langle(13)\rangle$, giving $R_0=1/8$. Thus cycles of lengths
$7,8,9$ give ratios below, equal to and above one, respectively.
Testing only whether $a$ and $b$ commute would be insufficient.
For example two distinct transpositions in $A=B=S_3$ need not commute,
but $AB=BA$.

\section{An exclusion inside the distinguished subgroups}

Return to arbitrary finite $G$ and arbitrary $H_i$. Two subgroups
\emph{permute} if their set products agree in both orders, equivalently
if their product is a subgroup. The familiar condition that $H_1H_2$
be a subgroup implies \eqref{ineq} \cite[Condition~3]{mao}.
Here the products occur \emph{inside} $H_1$ and $H_2$.

\begin{proposition}\label{six}
If $R>1$, no two members of $(H_{12},H_{13},H_{14})$ permute, and
no two members of $(H_{12},H_{23},H_{24})$ permute. In particular
neither $H_1$ nor $H_2$ is abelian.
\end{proposition}

\begin{proof}
Write $(A,B,C,D)=(H_1,H_2,H_3,H_4)$ and
$(P,X,Y,S,V)=(H_{12},H_{13},H_{14},H_{23},H_{24})$.
Count the triples
\[
 N=\#\{(p,x,y)\in P\times X\times Y : pxy=1\}.
\]
This number is invariant under all permutations of the three subgroups.
Cycling the factors and reversing them while taking inverses generate
the permutations. If two subgroups permute, we may put them last for
this count. For instance if $XY$ is a subgroup then
\begin{equation}\label{lower}
 N=\ord{P\cap XY}\ord{X\cap Y}
  =\frac{\ord P\ord X\ord Y}{\ord{P(XY)}}
  \ge\frac{\ord P\ord X\ord Y}{\ord A}.
\end{equation}
Every element of $XY$ has $\ord{X\cap Y}$ factorizations. In the last
step we need only $P(XY)\subseteq A$.

Now restore the original ordering. For each $(x,y)$ with $xy\in P$
and every $s\in S,v\in V$, take $(sx,yv)\in C\times D$.
The product of these two entries lies in $B$, giving at most
$\ord B\ord{C\cap D}$ outputs. Factoring each entry shows that each
output has at most $\ord{S\cap X}\ord{Y\cap V}$ preimages. Thus
\begin{equation}\label{upper}
 N\ord S\ord V\le
   \ord B\ord{C\cap D}\ord{S\cap X}\ord{Y\cap V}.
\end{equation}
Combining \eqref{lower} and \eqref{upper} gives \eqref{ineq}.
Exchanging $A$ and $B$ proves the second assertion. Inside an abelian
group every two subgroups permute.
\end{proof}

In particular, \eqref{upper} alone gives
$R\le\ord P\ord X\ord Y/(\ord A N)$. A violation requires fewer
triples than the uniform ambient count inside \emph{each} of the two
distinguished subgroups. This strengthens the cyclic exclusion of
\cite[Corollary~2.8]{craven}.

\newpage
\section*{Verification and provenance}

\paragraph{Formal scope.}
The \href{https://a1gaoshanlaiyige.github.io/math-research-notes/ingleton/}
{companion files} use only the Lean 4.26.0 standard library.
They contain five source files.
\texttt{IngletonFamily} verifies the matrix group laws, coordinate
subgroups, counts and threshold $n\le q^2$.
\texttt{IngletonClass} proves the exact class and gives the class-$54$
offender. \texttt{IngletonWreath} gives a separate finite check of the
odd-order example. \texttt{IngletonProducts} proves
Proposition~\ref{six}. In \texttt{Amplification}, the declarations
\texttt{all\_cases}, \texttt{amplification}, \texttt{unchanged},
\texttt{violation\_iff} and \texttt{exists\_violation\_iff}
cover the counts, both branches of Theorem~\ref{amps} and the cyclic
existence criterion. The ratio identities use cross multiplication.
The generation arguments, the entropy interpretation and the
identification of the coordinate descriptions with the displayed
matrix construction are given here on paper.

\paragraph{Finite checks.}
The accompanying Python script builds the conjugates in small
wreath products, including nontransitive and nonfaithful actions, and
independently counts coset stabilizers for larger matrix examples.
The script also tests Proposition~\ref{six} in $S_4$ and $S_5$.
For fixed $H_1,H_2$, sort the candidates for $H_3,H_4$ by decreasing
$w(C)=|H_1\cap C|\,|H_2\cap C|/|H_{12}\cap C|$. Since $h_{34}\ge1$,
a whole tail may be skipped once
$h_{12}w(H_3)w(H_4)\le h_1h_2$. In $S_5$ the search gives 240 ordered
violating quadruples, all of ratio $16/15$, before identifying conjugates
or symmetries. These computations check instances only.

\paragraph{Provenance.}
This paper develops manuscript 001 of the author's archive
\cite{notes}, in particular Sections 1, 2, 4 and 6.
The contributor participated in the original research and verification.
AI tools assisted the original work. OpenAI Codex prepared this English
revision, extended the cyclic argument to arbitrary finite actions,
derived the overlap and converse statements, wrote the additional Lean
proof and finite checks and assisted with source comparison. The revision
has not undergone external peer review. No priority or least-order claim
is made.

\smallskip
{\footnotesize \copyright\ 2026 a1gaoshanlaiyige.
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\end{document}